\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.1in,textheight=9.1in,centering]{geometry}
\usepackage[hidelinks,pdftitle={A 9/4 bound for the Euclidean Steinitz constant in dimension three}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\supp}{\operatorname{supp}}
\title[A bound for the Euclidean Steinitz constant]{A $9/4$ bound for the Euclidean Steinitz constant\\ in dimension three}
\author{Zijun Meng}
\date{27 December 2026}
\subjclass[2020]{52A40, 46N10}
\keywords{Steinitz lemma, rearrangement of vectors, partial sums, Euclidean ball}
\begin{document}
\begin{abstract}
Every finite zero-sum family of vectors in the Euclidean unit ball of
$\R^3$ admits an ordering with all partial sums of norm at most $9/4$.
This improves the bound $7/3$ in Question~18.2 of \emph{Forgotten open
questions}. More generally, we obtain $d^2/(d+1)$ in dimension $d\ge3$.
The proof keeps a weighted representation of the remaining sum.
When the next proposed step would leave the ball, a projection argument
allows one other vector to be taken first. The full bound is formalized in Lean~4.
\end{abstract}
\maketitle

\section{The rearrangement problem}
A walk in Euclidean space returns to its starting point, and each step has
length at most one. Reordering the steps preserves the endpoint but can
change how far the walk travels from home. How small a ball about the
starting point can we always keep the walk in?

Write $\norm{\cdot}$ for the Euclidean norm. For a finite index set $I$ of size
$N$, let $v_i\in\R^d$ satisfy $\norm{v_i}\le1$ and $\sum_{i\in I}v_i=0$.
The indices distinguish repeated vectors. The Euclidean Steinitz constant
$S(d)$ is the least $r$ such that every such family has an ordering
$i_1,\ldots,i_N$ of $I$ with
\[
  \left\|\sum_{a=1}^{k} v_{i_a}\right\|\le r
  \qquad(0\le k\le N).
\]
Question~18.2 of \cite[p.~38]{questions} asks whether either end of the
interval $\sqrt{6}/2\le S(3)\le7/3$ can be improved. The lower bound comes
from the construction of Damsteeg and Halperin \cite{dh}. The upper bound
is the three-dimensional case of Sevast'yanov's $d-1+1/d$ bound for
symmetric norms \cite[Corollary~2]{sev}. See \cite{ah} for background.

\begin{theorem}\label{thm:main}
For every integer $d\ge3$,
\[
 S(d)\le \frac{d^2}{d+1}=d-1+\frac1{d+1}.
\]
In particular, $S(3)\le 9/4$.
\end{theorem}

The improvement over the symmetric-norm estimate is $1/(d(d+1))$.
It concerns explicit constants in fixed dimensions. For large $d$ the
$O(\sqrt d)$ estimate of \cite{oai} has the optimal order of growth.
The value of $S(3)$ is still undetermined.

The proof separates the choice of a step from the decision to take it
immediately. In \cite[Lemma~3]{sev}, Sevast'yanov removes one index at a time
while maintaining a constraint on a weighted sum. Here the weights
represent the sum of the remaining vectors exactly. We allow one step
to be taken before its index is removed, and protect its weight in all
subsequent changes of representation.

In three dimensions the reason for the fraction $9/4$ is particularly
simple. If a proposed step would leave the ball, the vector back to the
origin from the proposed endpoint is a sum of at most three weighted
steps. One of them contributes more than $3/4$ in the direction back.
Taking that step first is safe. Keeping its weight at least $3/4$ then
leaves at most $1/4$ of that step to account for, alongside at most two
other unit vectors.

\section{A weighted representation}
For $R\subseteq I$ put $q_R=\sum_{i\in R}v_i$. We will remove indices from
$R$ one at a time. Usually we take step $v_k$ when we remove $k$. At any time we allow at most
one exception, an index $m$ whose step has already been taken but which is
still in $R$. We call this index \emph{marked}. Our position is then
$-q_R+v_m$ instead of $-q_R$.

A \emph{representation} on $R$ is a vector of weights $x\in[0,1]^R$ with
\[
                  \sum_{i\in R}x_i v_i=q_R.
\]
Its support $\supp x$ consists of the indices of positive weight. Initially
$R=I$ and $x=0$ works. A weight equal to one is especially useful. If
$y_k=1$, then deleting $k$ from both sides leaves a representation on
$R\setminus\{k\}$ with one fewer positive weight. The following lemma finds
such a weight while protecting the weight of a designated index.

\begin{lemma}\label{lem:move}
Suppose $R\ne\varnothing$ has a representation $x$ with $|\supp x|\le d$.
For any $j\in R$ there is a representation $y$ with
\[
   |\supp y|\le d+1,\qquad y_j\ge x_j,\qquad y_k=1
   \quad\text{for some } k\in R .
\]
\end{lemma}

\begin{proof}
Write $Az=\sum_{i\in R}z_i v_i$. Among representations supported on at most
$d$ indices, choose $a$ maximizing $a_j$, breaking ties by minimizing
$|S|$ for $S=\supp a$. A maximizer exists since the feasible set is a
nonempty finite union of closed subsets of the cube. If any $a_i=1$,
we are done. Assume henceforth that all $a_i<1$.

We may assume that the vectors $v_i$ for $i\in S\setminus\{j\}$ are linearly
independent. Otherwise a nonzero dependence $e$ supported there gives
$Ae=0$ and $e_j=0$. Move from $a$ along $e$ until a moving coordinate
first reaches zero or one. This is possible because every moving coordinate
starts strictly between zero and one. Reaching one proves the lemma.
Otherwise we have preserved $a_j$ and reduced the support, a contradiction.

Next choose $u$ satisfying
\[
 Au=0,\qquad u_j>0,\qquad u_i\ge0\quad(i\notin S)
\]
so as to minimize the size of $T=S\cup\supp u$, where for a signed vector
the support means the set of nonzero coordinates. For instance, $\mathbf{1}-a$ satisfies the
three conditions since $A\mathbf{1}=Aa=q_R$. We claim $|T|\le d+1$. Indeed, if $|T|>d+1$,
there is a nonzero dependence $e$ supported on $T\setminus\{j\}$. By the
independence just proved, $e$ is nonzero somewhere outside $S$. Choose its
sign so that some such entry is positive. With
\[
        \lambda=\min_{\substack{i\in T\setminus S\\ e_i>0}}\frac{u_i}{e_i},
\]
the direction $u-\lambda e$ still satisfies the three conditions and
vanishes at an additional index outside $S$, contradicting minimality.

Finally move from $a$ along $u$ until a moving coordinate first hits zero
or one. The sign condition permits a positive move, and $u_j>0$ makes
the stopping time finite. The new representation is supported on $T$ and
its $j$th weight has increased. If no weight has reached one, at least one
index of $T$ has disappeared, leaving at most $d$ positive weights.
This contradicts maximality of $a_j$.
\end{proof}

\newpage
\section{Choosing the order}
Take $t=d/(d+1)$ and $r=d^2/(d+1)$. A mark of weight at least $t$
contributes at most $1-t$ to the norm bound, giving $d-t$ in total.
A projection estimate will find a mark whenever the norm exceeds $dt$.
These thresholds agree, since
\begin{equation}\label{eq:params}
              d-t=dt=r,\qquad tr\ge\frac32 ,
\end{equation}
with the inequality following from $t\ge3/4$ and $r\ge9/4$.

\begin{lemma}\label{lem:geometry}
Suppose $x$ is a representation on $R$ with $|\supp x|\le d$. Write $q=q_R$.
\begin{enumerate}
\item If $m\in R$ and $x_m\ge t$, then $\norm{-q+v_m}\le r$.
\item If $\norm q>r$, there is an $m\in R$ satisfying
\[
                 x_m\ge t \quad\text{and}\quad
                 \ip{q}{v_m}\ge t\norm q.
\]
For this $m$, if $\norm w\le1$ and $p=-w-q$, then
$\norm{p+v_m}\le\norm p$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion, isolate the term with index $m$. Then
\[
 \norm{-q+v_m}
 \le (1-x_m)\norm{v_m}+\sum_{i\in\supp x\setminus\{m\}}x_i\norm{v_i}
 \le 1-t+(d-1)=r .
\]
For the second, project onto $e=q/\norm q$. The sum
\[
       \sum_{i\in\supp x}x_i\ip{e}{v_i}=\norm q>dt
\]
has at most $d$ terms. Some product exceeds $t$. Both factors are at most
one and the first is nonnegative, so both exceed $t$. For this index $m$,
\[
    \ip p{v_m}=-\ip w{v_m}-\ip q{v_m}
      \le 1-t\norm q \le -\tfrac12
\]
by \eqref{eq:params}. Thus
$\norm{p+v_m}^2=\norm p^2+2\ip p{v_m}+\norm{v_m}^2\le\norm p^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove by induction on $|R|$ that the walk can be completed from either
of the following states, given a representation $x$ on $R$ supported on at
most $d$ indices.
\begin{itemize}
\item \emph{Unmarked.} The unused indices are $R$, the position is
$p=-q_R$, and $\norm p\le r$.
\item \emph{Marked.} For some $m\in R$ with $x_m\ge t$, the unused
indices are $R\setminus\{m\}$ and the position is $p=-q_R+v_m$.
Lemma~\ref{lem:geometry}(1) gives $\norm p\le r$.
\end{itemize}
Completion means taking precisely the unused steps, keeping every position
in the ball of radius $r$ about zero. The case $R=\varnothing$ is immediate.

For nonempty $R$, apply Lemma~\ref{lem:move}, choosing $j=m$ if there
is a mark and choosing $j$ arbitrarily otherwise. Take the resulting $y$
and any $k$ with $y_k=1$. Put $R'=R\setminus\{k\}$ and $q=q_{R'}$.
The restriction of $y$ to $R'$ represents $q$ on at most $d$ indices.

\emph{If there is a mark $m$,} we have $y_m\ge x_m\ge t$. If $k=m$, we
simply clear the mark and pass to the unmarked state on $R'$. The position
does not change, since $-q_R+v_m=-q$. If $k\ne m$, take step $v_k$.
The new position is $-q+v_m$, so we are in the marked state on $R'$.
In both cases induction applies.

\emph{If there is no mark,} taking $v_k$ would give $p+v_k=-q$.
When $\norm q\le r$ we do this and continue unmarked on $R'$. Otherwise
apply Lemma~\ref{lem:geometry}(2) on $R'$ with $w=v_k$. It gives an index
$m\in R'$ with $y_m\ge t$. Take $v_m$ first and $v_k$ second. At the
intermediate position $\norm{p+v_m}\le\norm p\le r$, and after the two
steps the position is $-q+v_m$. This is the marked state on $R'$, with
unused indices exactly $R'\setminus\{m\}$.

Every transition decreases $|R|$, even when a mark is cleared without a
step. Starting with $R=I$, all weights zero and no mark proves the theorem.
\end{proof}

\subsection*{An example of the two-step choice}
Let $e$ be a unit vector in $\R^3$ and consider three copies each of $e$
and $-e$. Suppose two steps $-e$ have been taken. The position is $-2e$,
and the four remaining steps are $-e,e,e,e$. Their sum $2e$ has the
representation $(0,1,1,0)$. The new weights $(1,1,1,1)$ satisfy
Lemma~\ref{lem:move}. Removing the first index and taking its step at once
would put the walk at $-3e$. Taking a positive step first brings the
walk to $-e$, and the negative step then returns it to $-2e$.
All three positive indices are still in $R'$, but one is marked. Only
two positive steps remain to be taken.

\section*{Formal verification}
The accompanying Lean~4 development proves Theorem~\ref{thm:main} for
finite families in real inner product spaces of dimension at most $d$.
The lemma \texttt{Steinitz.sparse\_step} is in \texttt{SparseStep.lean}.
The file \texttt{Steinitz.lean} proves \texttt{Steinitz.euclidean\_steinitz}
and its specialization \texttt{Steinitz.steinitz\_three}. The latter asserts the existence of a
list $L$ of indices satisfying the following three conditions.
\begin{enumerate}
\item \texttt{L.Nodup} ensures that no index occurs twice.
\item \texttt{L.toFinset = univ} ensures that every index occurs.
\item For every natural number $n$, the vectors indexed by the first
$n$ entries of $L$ have sum of Euclidean norm at most $9/4$.
\end{enumerate}
The axiom audit reports only propositional extensionality, classical
choice and quotient soundness. The project pins Lean~4.34.1 and mathlib.
Run \texttt{lake build} in the project directory to check both files.

\section*{Use of artificial intelligence}
GPT-6.3 Astra is used to assist in this project, including selecting this question, developing the argument,
searching for the cuts, writing the verification code and drafting the text.

\end{document}